\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=24mm,right=24mm,top=25mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            pdfusetitle,bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\FF}{\mathbb{F}}

\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Qbar}{\overline{\QQ}}
\newcommand{\Ql}{\QQ_\ell}
\newcommand{\Zl}{\ZZ_\ell}
\newcommand{\Qlbar}{\overline{\QQ}_\ell}

\newcommand{\GQ}{G_{\QQ}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\End}{\mathrm{End}}

\newcommand{\Tr}{\mathrm{Tr}}

\newcommand{\disc}{\mathrm{disc}}

\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\lift}{\mathcal{A}_*}
\newcommand{\extlink}[2]{\href{#1}{#2}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{computation}{Computation}{Computations}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/notation/begin}{\crefalias{theorem}{notation}}
\AddToHook{env/computation/begin}{\crefalias{theorem}{computation}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/question/begin}{\crefalias{theorem}{question}}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{notation}{Notation}{Notations}
\Crefname{notation}{Notation}{Notations}
\crefname{computation}{Computation}{Computations}
\Crefname{computation}{Computation}{Computations}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{question}{Question}{Questions}
\Crefname{question}{Question}{Questions}

\newcommand{\cO}{\mathcal O}
\newcommand{\Norm}{\operatorname{N}}

\newcommand{\Lam}{\Lambda}
\newcommand{\GLK}{\GL_d(K_\lambda)}

\newcommand{\ddd}{\mathrm{dR}}
\newcommand{\Adele}{\mathbb A}
\newcommand{\HH}{\mathcal H}

\newcommand{\atc}{\texttt{galoisReciprocity}}
\newcommand{\ATCref}{\cite{ATC}}
\begin{document}
\title[Ramification of fields of factors of Frobenius powers]{Ramification of fields of factors of Frobenius powers and irreducibility at every prime}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\email{vedranmendusic@gmail.com}
\dedicatory{Research manuscript}
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Ramification of fields of factors of Frobenius powers and irreducibility at every prime}}
\date{1 January 2027}
\begin{abstract}
For a compatible system of rank $d$, we prescribe finitely many
coefficient places with distinct residue characteristics and large
special linear or symplectic image. On a single set of Frobenius
places of positive natural density, every degree-$k$ factor of
every positive Frobenius power requires ramification divisible
by $d/\gcd(d,k)$ at every place above each prescribed place.
The divisor is attained at any one chosen place.
Together with a field of coefficients for irreducible
subrepresentations, infinitely many large images imply absolute
irreducibility at every coefficient place after every finite base
extension. For geometric systems we obtain the field from the
external arithmetic tensor curve reciprocity theorem. We apply
this implication to the rank-ten factor of a reciprocal double
octic and to a dense family of rational fibres.
\end{abstract}
\maketitle
\tableofcontents

\section{A uniform condition on factor fields}\label{ram:setup}
When a factor of a Frobenius polynomial varies with the prime,
its coefficients may generate a different number field each time.
One way to rule out a common field for these factors is to force
ramification at prescribed places. We give such a test on a single
open set of Frobenius elements, including all their positive powers.
For comparison, Zywina \cite{Zywina} studies splitting and fields
generated by Frobenius roots for reductions of abelian varieties
under hypotheses on their monodromy. Our argument uses a local
condition near the identity and finite Chebotarev.

\subsection{Systems and large places}
Let $F,K$ be number fields, our base and coefficient fields.
We write $\overline H$ for a chosen algebraic closure of a field
$H$, $K_\lambda$ for a completion, $\kappa(v)$ for a residue field
and $\mathcal O_H$ for the valuation ring of a nonarchimedean
local field $H$. For a finite extension $F'/F$ inside $\overline F$,
write $G_{F'}=\Gal(\overline F/F')$.
For a finite place $v$ of $F$, write $F_v^{\rm geom}$ for geometric
Frobenius at $v$, understood up to conjugation at unramified places.
Outside a finite set of $v$, let $P_v\in K[X]$ be monic of fixed degree
$d\ge2$. A system for these polynomials consists of continuous
representations
\[
 \rho_\lambda:G_F=\Gal(\overline F/F)\longrightarrow \GLK
\]
at a set of finite places of $K$. At each $\lambda$, except for
finitely many $v$ including those above the residue characteristic
$a_\lambda$, assume unramifiedness and
\[
 \det(XI-\rho_\lambda(F_v^{\rm geom}))=P_v(X).
\]
The exceptional set can depend on $\lambda$. For a monic polynomial
$P=\prod_j(X-\alpha_j)$ write $P^{[n]}=\prod_j(X-\alpha_j^n)$.
Write $e(w/\lambda)$ for the ramification index at a place $w$
above $\lambda$ in a finite extension of $K$.
The coefficients of $P^{[n]}$ belong to the original field by symmetry, and its
roots are counted with multiplicity.

Call $\lambda$ \emph{large} if $a_\lambda\nmid 2d$ and, after a
change of basis over $K_\lambda$, the image contains an identity
neighbourhood in $\SL_d(K_\lambda)$ or, for even $d$, in
$\Sp_d(K_\lambda)$ for the standard alternating form. No condition
is imposed on how small the neighbourhood may be.

\begin{maintheorem}[Ramification for all powers]\label{ram:a}
Let $\Lam$ be a nonempty finite set of large places with pairwise
distinct residue characteristics. There is a set of places $v$ of
$F$ of positive natural density such that the following assertions
hold simultaneously for every $v$ in the set.
For every $n\ge1$, every finite $L/K$ and every monic degree-$k$
factor of $P_v^{[n]}$ over $L$, $1\le k\le d$, one has
\begin{equation}\label{ram:div}
 \boxed{\quad \frac{d}{\gcd(d,k)}\ \mid\ e(w/\lambda)
          \qquad(\lambda\in\Lam,\ w\mid\lambda).\quad}
\end{equation}
Moreover, for each chosen $\lambda\in\Lam$ and $k$ there are $L/K$
and $w\mid\lambda$ attaining equality in the sense
$e(w/\lambda)=d/\gcd(d,k)$, with a degree-$k$ factor over this
same $L$ for every $n\ge1$.
\end{maintheorem}

For instance, if $d=10$, factors of degrees $4$ and $6$ both
require ramification divisible by $5$. A linear factor requires
ramification divisible by $10$. A field unramified at even one
prescribed place cannot contain the coefficients of any proper
factor, whatever power is taken. The attainment assertion is
separate for each chosen place and degree.

\subsection{From auxiliary places to every coefficient place}
A representation is \emph{strongly absolutely irreducible} if it is
absolutely irreducible on $G_{F'}$ for every finite $F'/F$.
At a coefficient place $\xi$ consider the following field property.
For every finite $F'/F$ and every absolutely irreducible
subrepresentation $V$ of $\rho_\xi|_{G_{F'}}$ over
$\overline{K_\xi}$, the coefficients of its Frobenius polynomials
at all but finitely many places of $F'$ lie in a single number
field inside $\overline{K_\xi}$. The field may depend on $F',\xi,V$.

\begin{maintheorem}[Propagation of irreducibility]\label{ram:b}
Suppose that the system has infinitely many large places. At every
place $\xi$ satisfying the field property, $\rho_\xi$ is strongly
absolutely irreducible. In particular this holds at every coefficient
place of a geometric system, using the external reciprocity input of
\cref{field}.
\end{maintheorem}

Here geometric means finitely ramified and de Rham at every place
above the residue characteristic, on the underlying rational
local representation. The field property alone is the additional
arithmetic input in the first assertion. The proof will not
require choosing an auxiliary place that splits in a given field.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[font=\footnotesize,nd/.style={draw=black!65,rounded corners=2pt,align=center,inner sep=4pt,text width=37mm,minimum height=11mm},edge/.style={-{Stealth[length=4pt]},black!70}]
\node[nd] (x) at (0,0) {Local Eisenstein\\condition};
\node[nd] (y) at (5,0) {Simultaneous open set\\and Chebotarev};
\node[nd,fill=black!5] (z) at (10,0) {Ramification\\\cref{ram:a}};
\node[nd] (atc) at (0,-1.55) {External reciprocity\\for geometric systems};
\node[nd] (k) at (5,-1.55) {Field for one\\subrepresentation};
\node[nd,fill=black!5] (b) at (10,-1.55) {Irreducibility\\\cref{ram:b}};
\draw[edge](x)--(y);\draw[edge](y)--(z);\draw[edge](atc)--(k);
\draw[edge](k)--(b);\draw[edge](z)--(b);
\end{tikzpicture}
\end{center}

\section{A local construction stable under all powers}\label{ram:local}
Let $H$ be a finite extension of $\QQ_a$, with $a$ a rational
prime not dividing $2d$. Fix a uniformiser $\pi$ and extend the
valuation $v_H(\pi)=1$ to an algebraic closure. For an integer
$m>v_H(a)/(a-1)$ consider the set
\[
 \mathcal U_m=\left\{g\in\GL_d(H):
   \det\!\big(XI-\pi^{-m}(g-I)\big)
             \text{ is Eisenstein at }\pi\right\}.
\]
This is conjugacy invariant and open in the ambient general linear
group. Indeed all nonleading coefficients must lie in $\pi\cO_H$
and the constant coefficient must lie outside $\pi^2\cO_H$.

\begin{lemma}\label{ram:locallemma}
Every identity neighbourhood in either of the groups allowed above
meets $\mathcal U_m$ for all sufficiently large $m$. For any
$g\in\mathcal U_m$ and any of its eigenvalues $\alpha$,
\begin{equation}\label{ram:val}
 v_H(\alpha^n-1)=m+\frac1d+v_H(n)\qquad(n\ge1).
\end{equation}
\end{lemma}
\begin{proof}
The polynomial $X^d-\pi$ is Eisenstein. Write $D=H(s)$ with
$s^d=\pi$. It has degree $d$ and $v_H(s)=1/d$. We use
multiplication operators on the fixed $H$-space $D$.

For the special linear case let $y=1+\pi^m s$ and
$x=y^d/\Norm_{D/H}(y)$. Multiplication by $x$ has determinant
one since its norm is one. We have
$\Norm_{D/H}(y)=1-(-\pi^m)^d\pi$ by taking the product over
all roots of $X^d-\pi$. The linear term $d\pi^m s$ in $y^d-1$
has valuation $m+1/d$ and all higher terms have larger valuation.
The norm correction has valuation $md+1$ in its difference from
one. Thus $v_H(x-1)=m+1/d$.

For the symplectic case $d$ is even. Let $\tau$ be the involution
of $D$ with $\tau(s)=-s$ and take
\[
 \langle u,v\rangle=\Tr_{D/H}\big(su\tau(v)\big),
 \qquad x=\frac{1+\pi^m s}{1-\pi^m s}.
\]
Trace invariance under $\tau$ shows that the form is skew-symmetric,
hence alternating. It is nondegenerate by the nondegenerate trace
pairing, since multiplying by $s$ and applying $\tau$ are bijective.
The identity $x\tau(x)=1$ makes multiplication by $x$ symplectic.
As $2$ is a unit, $v_H(x-1)=m+1/d$. Choose a symplectic basis
once, independently of $m$.

In both constructions the matrix tends to $I$ as $m$ grows.
The conjugates of $(x-1)/\pi^m$ have valuation $1/d$. Each
nonleading coefficient of its multiplication polynomial is a
sum of terms of positive valuation and belongs to $H$, so is in
$\pi\cO_H$. The constant term has valuation exactly one. This
proves the neighbourhood assertion.

Conversely every root $\theta$ of a monic Eisenstein polynomial
of degree $d$ has valuation $1/d$. Indeed reduction gives positive
valuation, and comparison of the leading and constant terms gives
$d\,v_H(\theta)=1$. Hence $v_H(\alpha-1)=m+1/d$ for
$g\in\mathcal U_m$. If $v_H(t)>v_H(a)/(a-1)$, the first term of
$(1+t)^a-1$ has strictly smaller valuation than the remaining ones.
For exponents prime to $a$ the linear term likewise dominates.
Writing $n$ as a power of $a$ times a unit and iterating proves
\eqref{ram:val}.
\end{proof}

\begin{corollary}\label{ram:factor}
For every $g\in\mathcal U_m$, every $n\ge1$ and every extension
$H'/H$ of finite degree, a monic degree-$k$ factor $Q$ of
$\det(XI-g^n)$ over $H'$ satisfies
$d/\gcd(d,k)\mid e(H'/H)$.
\end{corollary}
\begin{proof}
By \eqref{ram:val}, $Q(1)\ne0$ and
\[
 v_H(Q(1))=k(m+v_H(n))+k/d\ \in\
                    \frac1{e(H'/H)}\ZZ .
\]
The denominator in lowest terms is $d/\gcd(d,k)$.
\end{proof}

\section{Simultaneous Frobenius conditions and exact divisors}\label{ram:simul}
We first verify the independence needed near the identity. The
images may have common finite quotients, so the joint image need
only contain a product of sufficiently small open subgroups.

\begin{lemma}\label{ram:compact}
For $\lambda\in\Lam$ put $\Gamma_\lambda=\rho_\lambda(G_F)$.
The image $\Gamma$ of $G_F$ in $\prod_{\lambda\in\Lam}\Gamma_\lambda$
contains a product $\prod_{\lambda\in\Lam}V_\lambda$ with
$V_\lambda$ open in $\Gamma_\lambda$.
\end{lemma}
\begin{proof}
Each compact group $\Gamma_\lambda$ preserves a lattice. Indeed
the sum of the translates of any lattice contains that lattice
and lies in one fixed dilate by compactness. In a lattice basis
let $N_\lambda$ be the kernel of reduction modulo the maximal
ideal on $\Gamma_\lambda$. This open normal subgroup is
pro-$a_\lambda$, since successive congruence quotients embed
in the additive matrix group over the residue field.
The intersection $C=\Gamma\cap\prod_\lambda N_\lambda$ is open
of finite index in $\Gamma$. Its projection $V_\lambda$ to
$\Gamma_\lambda$ is compact of finite index, hence open.

For any $c\in C$ and fixed $\lambda$, choose positive integers
$b_j$ congruent to $1$ modulo $a_\lambda^j$ and to $0$ modulo
$a_\mu^j$ for $\mu\ne\lambda$. These exist by the Chinese
remainder theorem. The powers $c^{b_j}$ converge to the tuple
having $\lambda$-coordinate $c_\lambda$ and identity elsewhere,
as is seen in each finite prime-power quotient. This tuple lies
in the closed group $C$. Multiplying such tuples shows that
$C=\prod_\lambda V_\lambda$.
\end{proof}

\begin{proof}[Proof of \cref{ram:a}, divisibility]
At each $\lambda$ the group $V_\lambda$ still contains an identity
neighbourhood in the prescribed special linear or symplectic group.
Choose $m_\lambda$ by \cref{ram:locallemma} with $H=K_\lambda$.
By \cref{ram:compact}, the simultaneous condition
$g_\lambda\in\mathcal U_{m_\lambda}$ cuts out a nonempty
open conjugacy-invariant subset of $\Gamma$. Choose an element
$g$ there and an open normal subgroup $N\subset\Gamma$ for which
$gN$ lies in this subset. Such subgroups form a neighbourhood
basis, for instance by simultaneous lattice congruences.
The preimage of the conjugacy class of $gN$ in $\Gamma/N$ is
still contained in the required open set.

The finite quotient $\Gamma/N$ defines a finite Galois extension
of $F$. By Chebotarev \cite{Serre} the places with geometric
Frobenius in the chosen class have positive natural density,
equal to the class size divided by $|\Gamma/N|$. Using arithmetic
Frobenius instead amounts to the inverse class. Remove the finitely
many exceptional places for $\lambda\in\Lam$. For any remaining
$v$, $P_v^{[n]}$ is the characteristic polynomial of
$\rho_\lambda(F_v^{\rm geom})^n$ for every $\lambda\in\Lam$,
even without a semisimplicity assumption. A factor over $L$ gives
a factor over $L_w$ for every $w\mid\lambda$. Apply
\cref{ram:factor} with $H'=L_w$. The same finite quotient and
the same class work for all powers and fields.
\end{proof}

\begin{proof}[Proof of \cref{ram:a}, attainment]
Fix $v,\lambda,k$ as in the theorem and an embedding of
$\overline K$ into $\overline H$ over $K$, where $H=K_\lambda$.
Take a root $\alpha$ of $P_v$. With $m=m_\lambda$, the element
$\theta=(\alpha-1)/\pi^m$ has Eisenstein polynomial of degree
$d$. Thus $D=H(\alpha)=H(\theta)$ is totally ramified of degree
$d$, with residue field equal to that of $H$.

The element $\theta^d/\pi$ is a unit. Lift its residue to
$u\in\cO_H^\times$. Then $\theta^d/(\pi u)$ has a $d$-th root
in $D$ by Hensel's lemma at $1$, since $a_\lambda\nmid d$.
Dividing $\theta$ by that root yields $\beta$ with
$\beta^d=\pi u$ and $D=H(\beta)$ by Eisenstein.
Set $H_0=H(\mu_d)$, unramified since the $d$-th roots of unity
lift from a finite residue extension. Over $H_0$ the polynomial
$X^d-\pi u$ remains Eisenstein. Its splitting field
$D_0=H_0(\beta)$ is cyclic of degree $d$, since automorphisms
act by multiplying $\beta$ by a $d$-th root of unity.

Write $h=\gcd(d,k)$. The field $H_1=H_0(\beta^h)$ has
ramification index $d/h$ over $H$, by Eisenstein over $H_0$.
The $d$ conjugates of $\alpha$ over $H_0$ form a free transitive
set under $\Gal(D_0/H_0)$ since $H_0(\alpha)=D_0$.
Thus $\Gal(D_0/H_1)$ has orbits of size $h$ on them.
Choose $k/h$ such orbits and form the monic polynomial $Q$
on their union. Its coefficients lie in $H_1$ and are algebraic
over $K$ as symmetric functions of selected roots of $P_v$.
Let $L$ be the extension of $K$ they generate and let $w$ be
the place induced by the embedding. Then $L_w\subset H_1$,
so $e(w/\lambda)$ divides $d/h$. The reverse divisibility
has already been proved. Finally $Q^{[n]}$ belongs to $L[X]$
and divides $P_v^{[n]}$ for every $n$.
\end{proof}

\section{Excluding a common field for a proper factor}\label{ram:field}
We apply the ramification theorem only after choosing the field
of a putative subrepresentation. The freedom to take powers
will account for all residue degrees in a base extension.

\begin{proof}[Proof of \cref{ram:b}]
Fix $\xi$ and a finite extension $F'/F$. Suppose that
$\rho_\xi|_{G_{F'}}$ has a nonzero proper invariant subspace
over $\overline{K_\xi}$. Choose one of minimal positive dimension
$k$, giving an absolutely irreducible representation $V$.
The entries of a basis of this subspace lie in a finite extension
$E/K_\xi$. The span over $E$ is stable, as one sees by solving
for coordinates with a nonzero $k$-row minor of the basis matrix.
It inherits continuity. This argument uses no invariant complement.

By the field property, after adjoining $K$ to the number field
for $V$ inside $\overline{K_\xi}$, we have a finite extension
$L/K$ over which
\[
 Q_{v'}(X)=\det(XI-F_{v'}^{\rm geom}\mid V)
\]
is defined for all but finitely many $v'$ of $F'$. Choose a large
$\lambda\ne\xi$ unramified in $L/K$, which is possible since only
finitely many places ramify. Apply \cref{ram:a} with
$\Lam=\{\lambda\}$ and choose $v$ in its set away from the
exceptions for $\xi$, the places below the exceptional $v'$ and
the ramification of $F'/F$. For any $v'\mid v$ put
$n=[\kappa(v'):\kappa(v)]$. The image of geometric Frobenius
at $v'$ acts in the ambient unramified representation as the
$n$-th power of geometric Frobenius at $v$, up to conjugacy.
Consequently
\[
                 Q_{v'}\ \mid\ P_v^{[n]}\quad\text{in } L[X].
\]
Indeed the divisibility holds over $\overline{K_\xi}$ by the
invariant subspace, and monic division has the same remainder
over $L$. Since $0<k<d$ and all $e(w/\lambda)=1$, this contradicts
\eqref{ram:div}.

For the geometric assertion, at a place $v'$ above a good $v$ the
coefficients of $Q_{v'}$ are algebraic over $\QQ$ even before
invoking any field statement. Indeed they are elementary symmetric
functions, up to sign, of selected roots of $P_v^{[n]}$. Here we
use only divisibility over $\overline{K_\xi}$, which precedes the
choice of $L$. Moreover $V$ is finitely ramified and de Rham
at every place of $F'$ above the residue characteristic of $\xi$.
These properties persist under finite base extension, scalar
extension and taking subrepresentations. For the de Rham assertion,
one can work on the underlying rational representation. Scalar
extension gives a finite direct sum there, and the dimension
inequality for de Rham periods applied to a subspace and its
quotient forces equality for both if it holds for the whole space.
The field conclusion of \cref{field}, applied over
$F'$ to $V$, now supplies the required field. That conclusion
uses the arithmetic tensor curve theorem
\texttt{galoisReciprocity} \cite{ATC}. Even its cofinite version
suffices here.
\end{proof}

The auxiliary image is always taken over the original base $F$.
There is no regularity, polarisation or dimension constraint on
the hypothetical subrepresentation. The argument requires a single
number field for its polynomials. Algebraicity of each individual
coefficient alone would not bound the ramification of their fields.

\section{Coefficient descent for algebraic constituents}
An irreducible constituent over a finite extension of the base has algebraic
Frobenius coefficients away from finitely many places. Indeed its
polynomial selects roots of the ambient polynomial after taking powers.
\subsection{A field for entire good Euler factors}
Let $F$ be a number field, $G_F=\Gal(\overline F/F)$, $\ell$ a
rational prime, $E/\Ql$ finite and $V$ an absolutely irreducible
continuous $E$-linear representation of $G_F$ of dimension $d\ge1$.
Assume finite ramification and the de Rham property at each place
above $\ell$, taken on the underlying $\Ql$-representation. Call a
finite place $v$ good if $v\nmid\ell$ and $V$ is unramified at $v$.
Use geometric Frobenius $F_v^{\rm geom}$ and residue cardinality $q_v$.
Here $d$ denotes the dimension of the constituent under consideration,
which can be smaller than the rank of the original system.
We write $i=\sqrt{-1}$ in imaginary powers and take real logarithms
of positive real bases.
Write
\[
 \det(1-T F_v^{\rm geom}\mid V)=1+\sum_{r=1}^d(-1)^r c_{v,r}T^r.
\]

\begin{proposition}\label{field}
Assume the coefficients $c_{v,r}$ are algebraic over $\QQ$ away
from a finite set of good places. With the cofinite matching statement
of \atc\ in \ATCref, they belong to one number field away from that set.
In particular the projective traces $z_v(V)=c_{v,1}^d/c_{v,d}$
lie in that field there. The denominators are nonzero since Frobenius
acts invertibly.
\end{proposition}
\section{A countable family of joint spherical spectra}\label{sec:hecke}
Write $\Adele_F$ for the adele ring of $F$, put
$G=\GL_d(\Adele_F)$, and write $F_v$ for a completion at a finite
place, with integers $\mathcal O_v$ and uniformiser $\varpi_v$.
Our compact subgroup $K_v=\GL_d(\mathcal O_v)$ is inserted into
the single factor at $v$. In a unitary representation $\pi$, on
the subspace of $K_v$-fixed vectors set
\[
 h_{v,r}=\operatorname{diag}(\varpi_v I_r,I_{d-r}),\qquad
 T_{v,r}x=\sum_{gK_v\subset K_v h_{v,r}K_v}\pi(g)x
 \quad(1\le r\le d).
\]
Each coset is counted once. Right multiplication of its representative
by $K_v$ fixes the summand, and left multiplication permutes the
cosets, so the result is again $K_v$-fixed. For $r=d$ there is one
coset, acting by an invertible operator.

\begin{lemma}\label{heckecount}
Let $\HH$ be a separable Hilbert space with a unitary $G$-action.
Consider closed irreducible subrepresentations with continuous orbit
maps. For each one, at each finite place where there exists a common
nonzero $K_v$-fixed eigenvector for the $T_{v,r}$, record its
eigenvalues $(\lambda_{v,r})_{1\le r\le d}$. At the other places
record zero rows. The resulting arrays are well defined and form
an at most countable set. Different places may use different vectors.
\end{lemma}
\begin{proof}
On one such representation $U$ let $P$ be the average over $K_v$,
the orthogonal projection to $U^{K_v}$. For $h\in\GL_d(F_v)$
the compression $P\pi(h)P$ is integration against the bi-invariant
probability measure on its double coset. This probability measure
is unique by transitivity of the two compact group actions.
Transposition preserves each double coset by elementary divisors and
hence its probability measure. It reverses convolution. A convolution
of two such measures is again bi-invariant and supported on finitely
many double cosets by compactness of the product and openness of
$K_v$ locally. It is therefore fixed by transposition. Thus the
compressions commute. On the fixed space $T_{v,r}$ is the compression
for $h_{v,r}$ multiplied by its number of right $K_v$-orbits, since
these cosets have equal mass and the integrand is constant on each.

Every $g\in G$ is a product of a local element and an element
commuting with that entire local group. The second commutes with $P$,
so $P\pi(g)P$ on the fixed space commutes with every $T_{v,r}$.
For a common eigenvector $x\ne0$, irreducibility makes the span of
$\pi(g)x$ dense in $U$ and the span of $P\pi(g)x$ dense in the
fixed space. Each eigenvalue thus holds on that whole space by
boundedness. This proves uniqueness of the row.

For two nonorthogonal subrepresentations, projection of one onto
the other is a nonzero intertwiner, since the group action is
unitary. Its kernel is closed and invariant, hence zero. Interchanging
the roles gives the same in the other direction. Consequently the
sets of places admitting the required eigenvectors coincide and all
their recorded rows agree. Representatives for distinct arrays thus
give pairwise orthogonal nonzero subspaces in a separable space.
\end{proof}

\begin{lemma}[A tail version of descent]\label{patch}
Let $G$ be a profinite group and $z_n:G\to K$ locally constant
maps, $n\ge0$, to a set. Assume $z_n(x)=z_n(y)$ implies
$z_n(ax)=z_n(ay)$ for all $a\in G$. Suppose $G$ is covered by
countably many sets $P_i$ and that on each $P_i$ the maps $z_n$
are constant for $n\ge m_i$. The map $x\mapsto(z_n(x))_n$ has finite image.
\end{lemma}
\begin{proof}
If no nonempty clopen set has a constant tail, start with $U_0=G$.
Given $U_i$, skip an empty $P_i$ by setting $U_{i+1}=U_i$.
Otherwise take $x\in P_i$. Some $y\in U_i$ differs from $x$ at
some coordinate $n\ge m_i$. Take a nonempty clopen neighbourhood
$U_{i+1}\subset U_i$ of $y$ on which this coordinate is constant.
It misses $P_i$. Compactness gives a point in all $U_i$, contradicting
the cover. Thus there is a nonempty clopen set with a constant tail.
Finitely many left translates cover $G$ and each has a constant tail
from the same index. Each earlier coordinate has finite image by
compactness, proving the claim.
\end{proof}
\section{From the external statement to the spectral hypothesis}\label{sec:bridge}
All line numbers in this section, except those explicitly identified
as solution lines, refer to the challenge file at the revision in
\ATCref. We spell out the uses of existence data to ensure that a
change of comparison does not change the ambient Hilbert space.

\subsection{Quantifiers and localisations}
In lines 1168--1175 the coefficient prime, called $p$ there, is
$\ell$ here. After choosing closures, a standard period datum and
the number field $F$, one obtains a world $w$, elements $\phi_v$ of
degree one and completions $C$. For dimension $d>0$ one obtains an
atlas $A$ and cusps $B$ satisfying the stated soundness conditions.
These witnesses are common to every comparison, including the
measure used in the construction of the ambient space.
Only then is the isomorphism $\iota:\Qlbar\to\CC$ universally
quantified. Existence of at least one such field isomorphism is
already asserted in line 1170. The choices of closures in lines
541--565 identify with ordinary algebraic closures, with the unique
extensions of absolute values at complete nonarchimedean places.

Finite places in lines 16--34 and 291--299 are nonzero primes of
the ring of integers, with absolute norm $q_v$ and the usual residue
characteristic. The local fields in \texttt{Site} (lines 591--605)
are complete with dense image of $F$ by lines 926--938.
Algebraic integers have norm at most one by their monic equations
and the ultrametric inequality. The centre condition specifies
the prime ideal and hence the valuation up to positive scale.
The specified norm of the residue characteristic fixes the scale.
Indeed, units of the localised integer ring have norm one, and
the norm of a uniformiser is fixed by the ramification index.
Thus the local field is $F_v$. The embedding of algebraic closures
and equivariance identify the Galois homomorphism with restriction
along that embedding, up to the usual conjugacy of choices.

The degree is additive and the image of the degree-zero part is
exactly inertia by the residue criterion in lines 935--936. The
displayed lift of degree one acts on residues by $x\mapsto x^{q_v}$.
Every other element of degree one differs by one of degree zero.
Indeed the action of the $j$-th power of arithmetic Frobenius
to the algebraic residue field determines the integer $j$, since
its reductions detect $j$ modulo every positive integer.
The inverse in line 1103 therefore gives geometric Frobenius in
an unramified representation. In particular, restriction to the
degree-zero part tests ordinary unramifiedness.

\subsection{The period field and its action}
The term \texttt{Standard} in lines 754--755 supplies a recipe.
We use its de Rham clauses only. We recall the ordinary construction
of the period field in the form of \cite[Definition 6.1]{Scholze}
over the completed algebraic closure $\CC_\ell$ of $\Ql$.
The recipe's complete field is $\CC_\ell$ by the dense isometry
in lines 668--670. Its ring $T$ is identified by lines 672--678
with $\mathcal O_{\CC_\ell}^{\flat}$. The sequences are precisely
the coherent $\ell$-power roots with integral zeroth term. The given
multiplication and limiting addition are the operations on the tilt.
Hence the ring called $Q$ in lines 637--640 is
$A_{\rm inf}[1/\ell]$ with $A_{\rm inf}=W(T)$.

Let $D$ and $w_D:Q\to D$ denote the ring and map called $D,w$ in
the recipe. The composite of $A_{\rm inf}\to D$ with $\theta:D\to
\CC_\ell$ is Fontaine's map. Indeed line 685 puts the image of
$A_{\rm inf}$ in the unit ball, so the map is $\ell$-adically
continuous. Its prescribed action on Teichm\"uller elements in
line 684 determines it on Witt expansions, since $T$ is perfect.
Its kernel is $(\xi)$ by line 686. The scalar map from $\Zl$ in
lines 687--688 is canonical. Two unital ring maps from $\Zl$ into
$A_{\rm inf}$ agree modulo every $\ell^m$ by integer approximation,
and this Witt ring is $\ell$-adically separated.

Writing $t_D$ for the recipe parameter, lines 689--691 show that
$w_D$ induces compatible isomorphisms
\[
         Q/(\xi^m)\ \simeq\ D/(t_D^m),\qquad m\ge1 .
\]
Injectivity follows from the divisibility equivalence and
surjectivity from approximation. By lines 693--696 every compatible
system on the right comes from exactly one element of $D$, by choosing
representatives in $D$ and applying completeness. Thus $D$ identifies
as a $\Ql$-algebra with $B_{\ddd}^+$. The embedding and fraction
conditions of lines 699--703 identify the field of the datum with
$B_{\ddd}$. The given Galois action preserves $D$ in both directions
by line 706, applied also to inverse group elements. It preserves
the unique maximal ideal and hence is continuous for its powers.
Lines 707--710 prescribe the action on $A_{\rm inf}$ by the tilt of
the continuous extension of the action on $\Qlbar$. Inverting $\ell$
and using density in the ideal-adic completion determines the action
on $D$, hence on its fraction field. This identifies the action
without requiring any continuity assertion about the abstract
comparison isomorphism $\iota$.

\subsection{The scalar extension in the de Rham test}
Fix an embedding $E\hookrightarrow\Qlbar$ over $\Ql$ and set
$X=\Qlbar\otimes_E V$. Absolute irreducibility gives
\texttt{FRep.Simple}. Matrix entries are continuous after extension
by the isometry on $E$ and the finite linear combinations defining
the coefficient functions of lines 339--341. The inertia criterion
above gives \texttt{World.FinitelyRamified}.

At $v\mid\ell$, lines 911--914 and 971--975 give a lift as in
lines 794--801. Its embedding of $F_v$ in $\Qlbar$ is isometric,
so it agrees on $\Ql$ with the base embedding by density of the
rationals. Its conjugacy identity identifies the local group with
the corresponding subgroup of $G_{\Ql}$ by extension of the
embedding to the algebraic closures. This agrees with the ordinary
period action up to a change of embedding. By lines 860--861 it
remains to check the spanning assertion of lines 810--816.

In those lines, with the scalar conventions of lines 765--784,
the tensor product is $X\otimes_{\Ql}B_{\ddd}$ with $\Qlbar$
acting on the first factor. Let $V_0$ be the underlying
$\Ql$-representation of $V$. The map
\[
 V_0\otimes_{\Ql}B_{\ddd}\ \longrightarrow\ X\otimes_{\Ql}B_{\ddd},
 \qquad y\otimes b\longmapsto (1\otimes y)\otimes b
\]
commutes with the local actions. Its image spans the target over
$\Qlbar$ because $1\otimes V_0$ spans $X$. The ordinary de Rham
property supplies an invariant $B_{\ddd}$-basis on the left.
Its images are fixed vectors on the right. The $\Qlbar$-span of
their $B_{\ddd}$-multiples is the entire target, precisely the
required assertion. This uses the full underlying rational vector
space, so it accommodates a finite coefficient extension.
Together these verifications give \texttt{IrreducibleGeometric} in
lines 1098--1099.

\subsection{One separable ambient representation}
The completions of lines 366--376 are the ordinary completions of
$F$ by density, completeness and the given absolute values. Replacing
a nonarchimedean absolute value by a positive power preserves its
integers and topology. The restricted product in lines 387--396 is
therefore the adele ring. It is second countable by the countably
many open products cut out by integrality off a finite set. The
group $G$ inherits second countability by the map consisting of a
matrix and its inverse. Its quotient by the closed subgroup in lines
507--509 is second countable, since the quotient map is open.

Lines 510--513 give a finite invariant Borel measure on this quotient.
Its complex $L^2$ is a separable Hilbert space $\HH$. Indeed a
countable basis generates a countable Boolean algebra of sets,
and by the monotone class theorem every Borel set is approximable
in measure by this algebra. Approximation by step
functions with rational real and imaginary parts now gives
separability. Translation acts unitarily.

For each $\iota$, the existence part of \texttt{Correspondence.forward}
in lines 1144--1145 gives a cusp and an integer $a$ satisfying
\texttt{Match}. By lines 1053--1056 and 431--437 a twist of its
representation by the $it$-th power of the norm for some real $t$
embeds linearly and isometrically in $\HH$. The almost-everywhere
equalities there are equalities in $L^2$ for each group element and
vector. The image is closed by completeness and irreducible by
lines 74--105, since multiplying operators by nonzero scalars
preserves stable subspaces. Its orbit maps are continuous since
the original orbit maps are continuous and the norm is a continuous
character. For the latter assertion use the finite product of local
norms in lines 467--468 and 489--491 near each element, as the
integral invertible matrices outside finitely many places have
local norm one. Integrality here is imposed on both matrix and
inverse. By lines 481--483 and 492--496 each $h_{v,r}$ inserted
in the single factor has norm $q_v^{-r}$.

\subsection{Cosets, scalars and the field}
The local component of lines 439--445 embeds equivariantly into
the cusp before the twist. At a matched place the conditions of
lines 446--460 supply a nonzero fixed vector. Its image remains
fixed after twisting since the norm is one on $K_v$. The cells in
lines 46--65 index exactly the cosets used for $T_{v,r}$. Indeed
column lattices determine cosets $gK_v$, and the lattices in the
double coset contain $\varpi_v\mathcal O_v^d$ with quotient of
dimension $d-r$ modulo this latter lattice. Conversely each such
residue subspace gives a lattice in the double coset by lifting a
basis adapted to the subspace. Lines 497--498 enforce that every
chosen representative has exactly the required column lattice, so
the fallback case of the definition causes no ambiguity.

The roots in lines 1102--1108 are the geometric Frobenius eigenvalues
transported by $\iota$ and multiplied by $q_v^{-a/2}$. Taking the
$r$-th elementary symmetric function contributes $q_v^{-ar/2}$.
The Hecke formula contributes $q_v^{r(d-r)/2}$ and the spectral
twist $q_v^{-irt}$. Consequently
\[
 \lambda_{v,r}=q_v^{-irt}q_v^{r(d-r)/2}q_v^{-ar/2}\iota(c_{v,r}).
\]
In particular
\[
 \frac{\lambda_{v,1}^d}{q_v^{d(d-1)/2}\lambda_{v,d}}
                     =\iota(z_v(V)).
\]
Thus even the first and last operators suffice for the projective
trace when that sequence is already algebraic.

\begin{proof}[Proof of \cref{field}]
Choose a comparison $\iota_0:\Qlbar\to\CC$ and restrict to the
specified algebraic rows. In this proof $\Qbar$ denotes the
algebraic closure of $\QQ$ inside $\Qlbar$, so $\iota_0(\Qbar)$
is the field of algebraic numbers in $\CC$. For each element
$\sigma$ of $\Gal(\Qbar/\QQ)$, extend $\iota_0\sigma\iota_0^{-1}$
on $\iota_0(\Qbar)$ to an automorphism of $\CC$ by fixing a transcendence
basis and extending to the algebraic closure. Apply the preceding
calculation with this new comparison. The possible joint spectra are
countable by \cref{heckecount}, and the weight is integral. For a fixed
spectrum and weight, fix one matched good place. The last coefficient
is nonzero and has finitely many conjugates. Consequently $q_v^{idt}$
has finitely many possible values, giving at most countably many real
$t$ since $d\log q_v>0$. There are only countably many choices of the
place. Thus the conjugate coefficient arrays range through countably
many possibilities up to a finite set of rows.
Enumerate the places and apply \cref{patch} to their tuples of
conjugate coefficients. They are locally constant on the profinite
Galois group. Equality is preserved by left translation. The full
array has finite orbit, hence its stabiliser is closed of finite index
and open. Its fixed field contains every indicated coefficient.
\end{proof}

\section{A variant for projective traces alone}
The obstruction of \cref{ram:a} uses a field containing all
coefficients of a factor. In this section a single scalar per
place is sufficient under a different auxiliary-place condition.
For a representation $V$ of dimension $m$, put
\begin{equation}\label{pten:z}
 z_p(V)=\frac{\Tr(F_p^{\rm geom}\mid V)^m}{\det(F_p^{\rm geom}\mid V)}
\end{equation}
at an unramified prime $p$. In this section the base field is $\QQ$.

\begin{proposition}\label{pten:oneplace}
Let $(M_\lambda)$ be continuous $2g$-dimensional representations of
$\GQ$ over $\QQ_\lambda$ with nondegenerate alternating similitude
forms.  Suppose that, outside a fixed finite set and $p=\lambda$,
they are unramified with common rational Frobenius polynomials and
common rational multipliers $\mu_p$.  Suppose that for every number
field $L$ there are infinitely many primes $a$ split completely in
$L$ where the image on $M_a$ contains a neighbourhood of the identity
in $\Sp_{2g}(\QQ_a)$.  Then no $M_\ell$ admits a nonzero proper
nondegenerate subrepresentation $V$ over $\Ql$ whose projective traces
\eqref{pten:z} lie in one number field for cofinitely many primes.
In particular, by \cref{field} for subrepresentations of this system, this excludes every such absolutely
irreducible de Rham subrepresentation, using the indicated
external reciprocity assumption.
\end{proposition}

\begin{proof}
Suppose that $\dim V=2k$ with $0<k<g$ and fix a field of values $L$
as above.  Choose $a\ne\ell$ as in the statement and an embedding of
the algebraic numbers into $\overline{\QQ}_a$ taking $L$ into
$\QQ_a$.  Let $E/\QQ_a$ be unramified of degree $g$.  In a symplectic
basis take
\[
 h(x)=\operatorname{diag}(A_x,{}^t A_x^{-1}),\qquad x\in E^\times,
\]
where $A_x$ is multiplication by $x$ on $E$.  For $x$ near one this
matrix lies in the image.  Write $x_i$ for its $g$ conjugate parameters
and $y_i=x_i+x_i^{-1}$.  We can arrange that the $2g$ roots
$x_i,x_i^{-1}$ are distinct and that the values
\[
 \left(\sum_{i\in I}y_i\right)^{2k},\qquad |I|=k ,
\]
are pairwise distinct.  Indeed, over a splitting field the $x_i$
are independent coordinates on the restriction of scalars of the
multiplicative group.  For different $I,J$ the two Laurent polynomials
differ by inspection of a variable in $I\setminus J$.  All excluded
equalities thus define a finite union of proper closed subsets.
An open ball in $E$ is Zariski dense in the affine space of dimension
$g$ over $\QQ_a$, as is seen in a basis by polynomial interpolation.

The local Frobenius of $E/\QQ_a$ permutes the $g$ pairs in one cycle.
These properties persist on a neighbourhood of $h(x)$ in the
similitude group.  Indeed, over $E$ each simple root continues in its
own disjoint small ball by Hensel's lemma.  The Galois permutation of
the balls is unchanged, and the pairing now sends a root $z$ to
$\mu/z$ with $\mu$ the varying multiplier.  The finitely many
inequalities on sums of pairs persist by continuity.  Chebotarev
supplies a geometric $F_p$ in this neighbourhood avoiding all excluded
primes, by taking the conjugacy saturation of a nonempty open preimage
in $\GQ$.  By compatibility, the roots selected by $V$ form $k$
complete pairs there, since the restriction of the form is
nondegenerate.  Its projective trace is the indicated power of their
sum divided by $\mu_p^k$.  A single $g$-cycle moves every nonempty
proper subset, so this value is moved by local Frobenius, contrary
to its membership in $L\subset\QQ_a$.
\end{proof}

For rank ten the following elementary test is useful when only
the degree of one projective trace is known.
\begin{lemma}\label{pten:quintic}
Let $y_1,\ldots,y_5$ be distinct real roots of a polynomial with
group $S_5$ over a number field $L\subset\CC$.  For $c\in L^\times$
each $c(y_i+y_j)^4$, $i<j$, has degree ten over $L$.
\end{lemma}

\begin{proof}
Any rational linear relation among the $y_k$ has constant coefficients.
Indeed, subtracting its image by a transposition of two indices with
unequal coefficients would equate their roots.  Equality of two fourth
powers of pair sums implies equality up to sign of the real pair sums.
For distinct pairs, either sign yields a relation with nonconstant
coefficients.  The ten values are therefore distinct and form one
orbit under $S_5$.
\end{proof}

Indeed, suppose the ten eigenvalues form five reciprocal pairs
with common multiplier $\mu\in L^\times$, and their pair sums
are the roots of the quintic in the lemma. A nondegenerate
four-dimensional summand selecting two pairs has projective
trace $(y_i+y_j)^4/\mu^2$, of degree ten over $L$. This local
test does not presume a simultaneous choice of pair labels at
other places.

\section{Geometry of the reciprocal factor}\label{ram:app}
We now take base and coefficient fields both equal to $\QQ$. From this
point $K$ denotes the field of definition of a geometric involution and
$E$ denotes an elliptic curve. The compatible system has rank ten.
\subsection{Setting and standing facts}\label{ss:setting}
The objects and the facts quoted from the earlier papers of the series are fixed here. Let
\begin{equation}\label{eq:lift}
 \lift=\bigl((a_i,b_i)\bigr)_{1\le i\le4}=\bigl((1,2),\ (1,-9),\ (1,\tfrac79),\ (\tfrac17,-\tfrac12)\bigr),
 \qquad A_i=a_ib_i,\qquad \prod_{i=1}^4A_i=1 ,
\end{equation}
and $f_i(z)=(1-a_iz)(1-b_iz)$. Let $X$ be the smooth projective toric threefold of~\cite[Section~4]{SevenVIII}, a
small resolution of the closure in $(\mathbb P^1)^4$ of the torus $z_1z_2z_3z_4=1$, and let $Y\to X$ be the
smooth projective cover with group $\Gamma_0=\{\pm1\}^4$ constructed there, given over the torus by the four
equations $y_i^2=f_i(z_i)$; it is defined over $\QQ$. Let $\chi\colon\Gamma_0\to\{\pm1\}$ be the product of the
four coordinates and $e_\chi=\frac1{16}\sum_{\sigma\in\Gamma_0}\chi(\sigma)\sigma^*$. The quotient of $Y$ by the
kernel of $\chi$ is the double cover $w^2=f_1(z_1)f_2(z_2)f_3(z_3)f_4(z_4)$ of $X$. In the coordinates
$z_i=x_{i+1}/x_i$ on $\mathbb P^3$, the indices being read modulo four, one has
$\prod_if_i(z_i)=(x_1x_2x_3x_4)^{-2}\prod_i(x_i-a_ix_{i+1})(x_i-b_ix_{i+1})$, so this double cover is birational
to the double octic
\[
 w^2=\prod_{i=1}^4(x_i-a_ix_{i+1})(x_i-b_ix_{i+1}),
\]
which is called \emph{reciprocal} because $\prod_iA_i=1$~\cite{SevenX}. The following facts are used.
\begin{enumerate}[label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)},leftmargin=11mm]
\item\label{F1} \emph{The involution and the two factors}~\cite[Section~3 and Theorems~3.1, 5.1, 6.1]{SevenX}.
 Since $f_i(1/(A_iz))=f_i(z)/(A_iz^2)$, the map $z_i\mapsto1/(A_iz_i)$ preserves the torus and the branch
 locus. It extends to $X$ and lifts to an automorphism $J$ of $Y$ with $J^2=\id$, defined over
 $K=\QQ(\gamma_1,\gamma_2,\gamma_3)$ by $y_i\mapsto y_i/(\gamma_iz_i)$, where $\gamma_i^2=A_i$ and
 $\gamma_1\gamma_2\gamma_3\gamma_4=1$; it commutes with $\Gamma_0$, and its conjugate by an element of
 $\Gal(K/\QQ)$ is $J\circ\sigma$ with $\sigma\in\Gamma_0$, $\chi(\sigma)=1$. The operators
 $e_\pm=\frac12e_\chi(1\pm J^*)$ are therefore orthogonal idempotent correspondences of $Y$ defined over $\QQ$,
 with coefficients in $\ZZ[\frac12]$, and for every prime $\ell$
 \[
  W_\ell:=e_-H^3_{\et}(Y_{\Qbar},\Ql),\qquad U_\ell:=e_+H^3_{\et}(Y_{\Qbar},\Ql)\cong H^1_{\et}(E_{\Qbar},\Ql)(-1)
 \]
 have dimensions $10$ and $2$, where $E\colon y^2=\tfrac{10}{7}\,x(x-1)(x-\tfrac{35}{3})$.
\item\label{F2} \emph{Concentration and Hodge numbers}~\cite[Proposition~4.2]{SevenVIII},
 \cite[Theorem~3.1]{SevenX}. The projector $e_\chi$ is zero on $H^k(Y)$ for $k\ne3$. The Hodge structure
 $e_-H^3(Y(\CC),\QQ)$ has Hodge numbers $h^{3,0}=h^{0,3}=1$, $h^{2,1}=h^{1,2}=4$.
\item\label{F3} \emph{Pairing.} The cup product restricts to a perfect alternating pairing
 $W_\ell\times W_\ell\to\Ql(-3)$, equivariant for $\GQ=\Gal(\Qbar/\QQ)$, and $W_\ell$, $U_\ell$ are orthogonal;
 this follows from \ref{F1}, because automorphisms preserve the cup product.
\item\label{F4} \emph{Good reduction and traces}~\cite[Theorem~A and Proposition~7.1]{SevenIX},
 \cite[Section~4 and Theorem~5.1]{SevenX}. For a prime $p\notin S_0=\{2,3,5,7\}$ the reductions of the rows
 satisfy $a_ib_i\not\equiv0$, $a_i\not\equiv b_i$ and $s_1s_2s_3s_4\not\equiv1$ for all choices
 $s_i\in\{a_i,b_i\}$; under these conditions $Y$ has a smooth projective model over
 $\ZZ_{(p)}$ with its $\Gamma_0$-action. The lift $J$ acts after
 adjoining the $\gamma_i$. This is a finite \'etale base change
 because $2$ and all $A_i$ are units. The signed graph sums
 defining $e_\pm$ descend, since a change of these roots with
 fixed product permutes their terms without changing the signs. For $p\notin S_0$, $\ell\ne p$ and $q=p^r$ with $r\ge1$, put
 $a_q(E)=q+1-\#E(\FF_q)$. Then
 \begin{equation}\label{eq:traces}
  \Tr(F_p^r\mid W_\ell)=\tfrac12(D_q-C_q),\qquad \Tr(F_p^r\mid U_\ell)=-\tfrac12(C_q+D_q)=q\,a_q(E),
 \end{equation}
 where $F_p$ is a geometric Frobenius element, $C_q$ is the character sum of~\cite[Theorem~A]{SevenIX} and
 $D_q$ its twisted analogue~\cite[Section~4]{SevenX}; both are recalled in \cref{ss:data}. The twisted trace identity is proved in \cref{lem:twisted}.
 The untwisted formula of \cite[Proposition~7.1]{SevenIX} also
 holds with $\QQ_2$ coefficients at these odd $p$. Indeed $16e_\chi$
 is a signed sum of graphs. Compose each with the $q$-power Frobenius
 and apply the Lefschetz trace formula. The alternating traces are
 intersection numbers independent of the auxiliary prime. By \ref{F2}
 their signed sum is $-16$ times the middle trace, and we can divide
 in $\QQ_2$.
\end{enumerate}
These facts are the input of everything that follows. From them and the general
theory one obtains the following properties, which are all that the arguments of
\cref{sec:data,sec:structure} use; the references are given in
\cref{ss:general}.
\begin{enumerate}[label=\textup{(P\arabic*)},ref=\textup{(P\arabic*)},leftmargin=11mm]
\item\label{P1} For $p\notin S_0$ and $\ell\ne p$, $W_\ell$ is unramified at $p$ and
 $P_p(X)=\det(X-F_p\mid W_\ell)\in\ZZ[X]$ does not depend on $\ell$; its roots have complex absolute value
 $p^{3/2}$. The same polynomial is the characteristic polynomial of the crystalline Frobenius on
 $D_{\cris}(W_p)$.
\item\label{P2} $\GQ$ acts on $W_\ell$ through $\GSp(W_\ell)$ with multiplier $\chi_\ell^{-3}$, where
 $\chi_\ell$ is the cyclotomic character; $F_p$ has multiplier $p^3$, and
 \begin{equation}\label{eq:Rp}
  P_p(X)=X^5\,R_p\bigl(X+p^3/X\bigr),\qquad R_p\in\ZZ[Y]\ \text{monic of degree }5 .
 \end{equation}
\item\label{P3} $W_\ell$ is de~Rham at $\ell$ with filtration jumps
 (our Hodge--Tate weights, so $\Ql(1)$ has weight $-1$) $0,1,1,1,1,2,2,2,2,3$; in particular
 $\dim_{\Ql}\operatorname{gr}^0D_{\dR}(W_\ell)=1$. For $\ell\notin S_0$ it is crystalline.
\end{enumerate}
Write $\rho_\ell$ for the action of $\GQ$ on $W_\ell$,
$\mu$ for the symplectic multiplier and $w_r(p)=\Tr(F_p^r\mid W_\ell)$
for $p\notin S_0$, $p\ne\ell$. We abbreviate this trace to $w_r$
when $p$ is fixed. The \emph{algebraic monodromy group} $G_\ell$
is the Zariski closure of $\rho_\ell(\GQ)$ in $\GSp(W_\ell)$.
Group equalities in terms of absolutely irreducible summands are
understood after scalar extension to $\Qlbar$.
The Frobenius polynomials $P_p$ were computed for the ten primes $11\le p\le43$ (\cref{tab:frob}).

\subsection{The structure of the monodromy groups}\label{ss:thmA}
The following result holds at every coefficient prime using the
standing geometric facts. No reciprocity assumption is needed.

\begin{theorem}[Structure at every prime]\label{thm:A}
Let $\ell$ be a prime.
\begin{enumerate}
\item The representation $W_\ell$ of $\GQ$ is semisimple.
\item There are an integer $h_\ell\ge1$, integers $g_1,\dots,g_{h_\ell}\ge1$ with $g_1+\dots+g_{h_\ell}=5$, and
 an orthogonal decomposition into absolutely irreducible, pairwise non-isomorphic subrepresentations
 \begin{equation}\label{eq:thmA}
 \begin{gathered}
  W_\ell\otimes\Qlbar=\bigoplus_{i=1}^{h_\ell}D_i,\qquad\dim D_i=2g_i,\\
  \boxed{\;G_\ell=\Bigl\{(B_i)\in\prod_{i=1}^{h_\ell}\GSp(D_i)\ :\ \mu(B_1)=\dots=\mu(B_{h_\ell})\Bigr\}.\;}
 \end{gathered}
 \end{equation}
 In particular $G_\ell$ is connected, and $G_\ell=\GSp_{10}$ if and only if $h_\ell=1$, if and only if $W_\ell$
 is irreducible over $\Ql$.
\end{enumerate}
\end{theorem}

\section{Frobenius polynomials and Frobenius tori}\label{sec:data}

The properties \ref{P1}, \ref{P2}, \ref{P3} are derived from the standing facts; the ten Frobenius
polynomials are listed with the checks they were subjected to; and their Galois groups are determined, which
gives Frobenius tori of maximal rank.

\subsection{General facts}\label{ss:general}
The three properties follow from standard theorems.

\emph{Proof of \ref{P1}.} Let $p\notin S_0$ and let $Y_p$ be the reduction modulo $p$ of the smooth projective
model of \ref{F4}. For $\ell\ne p$, smooth and proper base change shows that $H^k_{\et}(Y_{\Qbar},\Ql)$ is
unramified at $p$ and isomorphic, compatibly with $\Gamma_0$, with $J$ and with Frobenius, to
$H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)$. The correspondence $e_-=e_-e_\chi$ is zero on $H^k$ for $k\ne3$ by
\ref{F2}, so by the Lefschetz trace formula for correspondences
\[
 \Tr(F_p^r\mid W_\ell)=-\sum_k(-1)^k\Tr\bigl(F_p^r\circ e_-\mid H^k_{\et}(Y_{p,\overline{\FF}_p},\Ql)\bigr)
\]
is, up to the factor $-\frac1{32}$, the intersection number on $Y_p\times Y_p$ of the graph of the $r$-th power
of the Frobenius endomorphism with the transpose of the cycle $E_-$ given by the signed sum of graphs $32e_-$ of \ref{F1}: a rational number
independent of $\ell$. Hence $P_p\in\QQ[X]$ does not depend on $\ell$. Its roots are eigenvalues of $F_p$ on
$H^3$ of a smooth projective variety over $\FF_p$, so they are algebraic integers of absolute value $p^{3/2}$
by Deligne~\cite{DeligneWeilII}, and $P_p\in\ZZ[X]$.

For the crystalline statement, recall that the crystalline cohomology of $Y_p$ is a Weil cohomology with a
Lefschetz trace formula, and that the K\"unneth projectors $\pi_k$ of $Y_p$ are algebraic, by Katz and
Messing~\cite[Theorem~2]{KatzMessing}. The trace of the idempotent induced by $e_-\circ\pi_k$ on $H^k_{\cris}$ is
$(-1)^k$ times an intersection number, hence equal to the trace of $e_-$ on $H^k_{\et}$, which is zero for
$k\ne3$; an idempotent of trace zero is zero. So $e_-$ vanishes on $H^k_{\cris}$ for $k\ne3$, and the Lefschetz
formula expresses the traces of the powers of the Frobenius endomorphism on $e_-H^3_{\cris}$ by the same
intersection numbers as above. By the crystalline comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $D_{\cris}(W_p)=e_-H^3_{\cris}(Y_p)\otimes\QQ$, with its Frobenius. Hence $P_p$ is the
characteristic polynomial of the crystalline Frobenius on $D_{\cris}(W_p)$.

\emph{Proof of \ref{P2}.} The cup product is $\GQ$-equivariant with values in $\Ql(-3)$, on which $\GQ$ acts by
$\chi_\ell^{-3}$ and $F_p$ by $p^3$. For $A\in\GSp_{10}$ with multiplier $m$,
let $\omega$ denote the alternating form. Since $\omega^5$ generates
the top exterior power in characteristic zero, $A^*\omega=m\omega$
implies $\det A=m^5$. The form conjugates $A$ to $m\,{}^t A^{-1}$,
so its eigenvalues, with multiplicities, are permuted by
$\alpha\mapsto m/\alpha$. Taking complementary products of eigenvalues
in $\det(X-A)=\sum_{i=0}^{10}c_iX^{10-i}$ gives
$c_{10-i}=m^5m^{-i}c_i$ and
\[
 X^{-5}\det(X-A)=c_5+\sum_{i=0}^4c_i\Bigl(X^{5-i}+\bigl(\tfrac mX\bigr)^{5-i}\Bigr).
\]
Since $X^k+(m/X)^k$ is a monic polynomial of degree $k$ in $Y=X+m/X$ with coefficients in $\ZZ[m]$, this
is $R(Y)$ for a monic quintic $R$ with coefficients in $\ZZ[m,c_1,\dots,c_5]$. With $A=\rho_\ell(F_p)$ and
$m=p^3$ this is~\eqref{eq:Rp}.

\emph{Proof of \ref{P3}.} By the de~Rham comparison theorem~\cite{Tsuji}, which is compatible with
correspondences, $W_\ell$ is de~Rham at $\ell$ and $D_{\dR}(W_\ell)=e_-H^3_{\dR}(Y/\QQ)\otimes\Ql$ with its Hodge
filtration, whose graded pieces have the dimensions $1,4,4,1$ given by \ref{F2}. For $\ell\notin S_0$ the
variety $Y$ has good reduction at $\ell$ by \ref{F4}, and $W_\ell$ is crystalline. \qed

\subsection{The ten polynomials}\label{ss:data}
For $q=p^r$ let $\eta_q$ be the quadratic character of $\FF_q^\times$ extended by zero, $f_i(z)=(1-a_iz)(1-b_iz)$,
$\varepsilon_i=\eta_q(A_i)$, $e_k$ the elementary symmetric functions of $\varepsilon_1,\dots,\varepsilon_4$, and
\[
 T_q=\sum_{\substack{z\in(\FF_q^\times)^4\\ z_1z_2z_3z_4=1}}\prod_{i=1}^4\eta_q\bigl(f_i(z_i)\bigr),\qquad
 C_q=T_q+e_1+(q+1)e_2+e_3 .
\]
The sum $D_q$ is the analogue of $T_q$ on translates of the
norm-one torus. The $z_i$ run through the elements of
$\FF_{q^2}^\times$ with $z_i^{q+1}=1/A_i$ and $z_1z_2z_3z_4=1$, and the character is $\eta_q$ of the values
$A_i\Tr_{\FF_{q^2}/\FF_q}(z_i)-a_i-b_i\in\FF_q$~\cite[Section~4]{SevenX}. Both sums are fourfold convolutions on
cyclic groups, of orders $q-1$ and $q+1$, and were evaluated for $r\le5$ and $11\le p\le43$
by the programs in \cref{sec:code}. For an exact route it suffices to compute
$T_q$ and $a_q(E)$ and use $w_r=-C_q-q a_q(E)$. The traces~\eqref{eq:traces} for $r\le5$ determine $P_p$ by Newton's
identities and the functional equation.

\begin{lemma}[Twisted trace by fixed points]\label{lem:twisted}
At every odd good reduction and for all extensions of size $q$,
$\Tr(F_q J^*\mid e_\chi H^3)=-D_q$. For $d$ reciprocal rows assume the same smooth projective construction,
the extension of the involution and an equivariant map to the
compactified base in $(\mathbb P^1)^d$ whose inverse image of the
torus is the given affine cover. Then the alternating trace on the
product-character part is the analogous twisted sum. When that
part is concentrated in the middle its trace has sign $(-1)^{d-1}$.
\end{lemma}
\begin{proof}
Here $F_q=F_p^r$. For the version with $d$ rows use the same product
constraint, $d$ square roots with product of the $\gamma_i$ equal to one,
and the product character on $\{\pm1\}^d$. We assume the same smooth
projective construction with $J$ acting by inversion on the base coordinates.
On geometric points compose the $q$-power endomorphism with $J$ and then
$\sigma\in\Gamma_0$. The trace formula applies over the algebraic closure
even when $J$ is not rational over the base field. All fixed points are simple
because the differential of Frobenius is zero. There are none on the boundary,
since a zero in any row is sent to a pole and conversely. On the torus the
fixed base coordinates satisfy $z_i^{q+1}=1/A_i$ and $\prod z_i=1$.
In particular they are in $\FF_{q^2}$.
If some $y_i=0$, the two choices of $\sigma_i$ cancel in the signed sum.
Otherwise each of the $2^d$ lifts has exactly one choice of signs, since
\[
 \sigma_i=\gamma_i z_i y_i^{q-1},\qquad
 (\gamma_i z_i y_i^{q-1})^2=A_i z_i^2 f_i(z_i^q)/f_i(z_i)=1 .
\]
In fact the fixed-point equation gives $\sigma_i=\gamma_i z_i^q y_i^{1-q}$,
the reciprocal of the displayed sign since $A_i z_i^{q+1}=1$.
The product is $(\prod y_i)^{q-1}$, independent of the lift. Now
$f_i(z_i)/z_i=A_i(z_i+z_i^q)-a_i-b_i$ is rational over $\FF_q$ and
$\prod_i f_i(z_i)=\prod_i(f_i(z_i)/z_i)$. Hence the product of signs equals
the quadratic character in $D_q$. Dividing the weighted count by $2^d$ gives
the alternating trace, by cyclic invariance of trace and the definition of
$e_\chi$. Apply \ref{F2} in four rows. Together with the untwisted identity
of \cite[Proposition~7.1]{SevenIX} this proves the two projector formulas
in \eqref{eq:traces} independently of the identification with $E$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrl@{}}
\toprule
$p$ & $w_1(p)$ & $a_p(E)$ & coefficients of $Y^4,Y^3,Y^2,Y,1$ in $R_p$\\
\midrule
$11$ & $-148$ & $4$ & $(148,\ 5\,280,\ -170\,368,\ -13\,970\,176,\ -224\,885\,760)$\\
$13$ & $-14$ & $2$ & $(14,\ -12\,792,\ -100\,048,\ 37\,436\,880,\ -114\,244\,000)$\\
$17$ & $-2$ & $6$ & $(2,\ -23\,256,\ 4\,624,\ 114\,846\,288,\ -1\,077\,086\,816)$\\
$19$ & $96$ & $0$ & $(-96,\ -20\,064,\ 1\,755\,904,\ 26\,338\,560,\ -2\,668\,974\,080)$\\
$23$ & $-168$ & $8$ & $(168,\ -41\,952,\ -7\,583\,744,\ -65\,409\,792,\ 10\,889\,172\,992)$\\
$29$ & $-150$ & $10$ & $(150,\ -66\,584,\ -9\,109\,712,\ 655\,966\,544,\ 61\,176\,977\,376)$\\
$31$ & $232$ & $-8$ & $(-232,\ -117\,056,\ 24\,109\,568,\ 1\,464\,287\,232,\ -121\,047\,744\,512)$\\
$37$ & $146$ & $2$ & $(-146,\ -222\,296,\ 30\,818\,928,\ 6\,231\,534\,672,\ 199\,290\,784\,096)$\\
$41$ & $6$ & $-2$ & $(-6,\ -279\,128,\ 779\,984,\ 14\,270\,506\,576,\ -281\,310\,159\,072)$\\
$43$ & $264$ & $-8$ & $(-264,\ -360\,512,\ 79\,048\,448,\ 31\,263\,424\,512,\ -5\,881\,431\,736\,320)$\\
\bottomrule
\end{tabular}
\caption{The Frobenius quintics $R_p$ of the fibre $\lift$, with $P_p(X)=X^5R_p(X+p^3/X)$,
$w_1(p)=\Tr(F_p\mid W_\ell)$, and the trace $a_p(E)$ of the elliptic factor.}\label{tab:frob}
\end{table}

\begin{computation}\label{comp:frob}
For the ten primes $11\le p\le43$ and $r\le5$: (a) the two direct sums were compared to an integer
convolution calculation through $p=31$. The direct floating-point calculations are
consistency checks. For the larger primes the integer route uses only $T_q$ and
the elliptic recurrence, avoiding any rounding assumption on $D_q$. (b) the second identity
of~\eqref{eq:traces} holds, with $a_q(E)$ obtained by counting points on $E$; (c) Newton's identities give
integers; (d) all ten roots of $P_p$ have absolute value $p^{3/2}$, verified exactly: the squarefree part of
$R_p$ has all its roots real and in the interval $|Y|\le2p^{3/2}$, by Sturm sequences; (e) the Newton polygon of
$P_p$ at $p$ is the Hodge polygon, with slopes $0,1^4,2^4,3$. Consequently the roots $\alpha+p^3/\alpha$ of
$R_p$ have $p$-adic valuations $0,1,1,1,1$; in particular $p\nmid w_1(p)$, and the coefficient of $Y^{5-i}$ in
$R_p$ is divisible by $p^{i-1}$ for $1\le i\le5$.
\end{computation}

\subsection{Galois groups}\label{ss:galois}
The Galois groups of the polynomials $P_p$ are certified by reductions modulo auxiliary primes.

\begin{lemma}\label{lem:WC5}
Let $m$ be a nonzero integer, $R\in\ZZ[Y]$ a monic quintic and $P(X)=X^5R(X+m/X)$. Assume that there are primes
$a,b,c_1,c_2$ such that
\begin{enumerate}
\item[\textup{(a)}] $R$ is irreducible modulo $a$;
\item[\textup{(b)}] $R$ modulo $b$ is the product of an irreducible quadratic and an irreducible cubic;
\item[\textup{(c)}] $P$ is irreducible modulo $c_1$;
\item[\textup{(d)}] $P$ modulo $c_2$ is squarefree with irreducible factors of degrees $3,3,4$ or $4,6$.
\end{enumerate}
Then the Galois group of $R$ over $\QQ$ is $S_5$, and the Galois group of $P$ is the group
$\mathcal W=(\ZZ/2)^5\rtimes S_5$, of order $3840$, of all permutations of the ten roots of $P$ that commute with
$\alpha\mapsto m/\alpha$.
\end{lemma}
\begin{proof}
By (c), $P$ is irreducible, hence separable. Its roots are $\alpha_i$ and $\alpha_i'=m/\alpha_i$, $1\le i\le5$,
where $x_i=\alpha_i+\alpha_i'$ are the roots of $R$. The Galois group $G$ of $P$ permutes the five pairs
$\{\alpha_i,\alpha_i'\}$, so $G\subset\mathcal W$; let $\pi\colon G\to S_5$ be the action on the pairs, which is
the action on the $x_i$, and $N=\ker\pi\subset(\ZZ/2)^5$, an element of $N$ being recorded by the set of pairs
whose two roots it exchanges.

By (a) and (b), $\pi(G)$ contains a $5$-cycle and an element of cycle type $(2,3)$, whose cube is a
transposition. Number the letters modulo five so that the cycle
acts by translation. Conjugating the transposition by all powers
of the cycle gives the transpositions on edges of a connected
graph, since their common nonzero step generates $\ZZ/5\ZZ$.
Transpositions along the edges of any connected graph generate
all transpositions, by conjugating along paths. Hence $\pi(G)=S_5$.

The subgroup $N$ is normalised by $G$, which acts on $(\ZZ/2)^5=\FF_2^5$ through $\pi(G)=S_5$ by permutation of
the coordinates; so $N$ is an $S_5$-stable subspace of $\FF_2^5$. Such a subspace is $0$, the line spanned by
$\mathbf 1=(1,1,1,1,1)$, the hyperplane $\{\sum v_i=0\}$, or $\FF_2^5$: if it contains a non-constant vector
$v$, say $v_i\ne v_j$, it contains $v+(ij)v=e_i+e_j$, hence all $e_k+e_l$, which span the hyperplane.

By (c) a Frobenius element $\varphi_1$ at $c_1$ acts on the roots as a $10$-cycle. Then $\pi(\varphi_1)$ is a
$5$-cycle, $\varphi_1^5\in N$, and $\varphi_1^5$ has no fixed point; so $\varphi_1^5$ exchanges the two roots of
every pair: $\mathbf 1\in N$. By (d) a Frobenius element $\varphi_2$ at $c_2$ has cycle type $(3,3,4)$ or $(4,6)$
on the roots. An orbit of length $k$ on the roots lies over an orbit of length $k$ or $k/2$ on the five pairs.
In the first case the two orbits of length $3$ lie over the same orbit of length $3$ on the pairs, and the orbit
of length $4$ over an orbit of length $2$, since the lengths on the pairs add up to $5$; in the second case the
orbit of length $6$ lies over one of length $3$ and the orbit of length $4$ over one of length $2$. In both
cases $\varphi_2^6$ is trivial on the pairs, fixes the six roots of the first kind, and acts on the four roots
of the orbit of length $4$ as $\varphi_2^2$, which exchanges the two roots of each of the two pairs. So $N$
contains a vector of weight $2$. A stable subspace containing $\mathbf 1$, of odd weight, and a vector of weight
two is $\FF_2^5$. Hence $N=(\ZZ/2)^5$ and $G=\mathcal W$.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rcccclll@{}}
\toprule
$p$ & group & $a,\ b$ & $c_1,\ c_2$ & root$/p$ & $H_p\bmod p$ & over $\QQ_2$ & over $\QQ_3$\\
\midrule
$11$ & split & -- & -- & $4,-4,-4,-4$ & $(1,1,1,1)$ & $(1,1,1,1,1)$ & $(1,1,1,1,1)$\\
$13$ & $S_5$ & $3,\ 7$ & $3,\ 19$ & -- & $(4)$ & $(1,4)$ & $(5)$\\
$17$ & $S_5$ & $7,\ 5$ & $109,\ 107$ & -- & $(1,1,1,1)$ & $(2,3)$ & $(1,4)$\\
$19$ & $S_4$ & $3,\ 7$ & -- & $4$ & $(1,3)$ & $(1,1,1,2)$ & $(1,4)$\\
$23$ & $S_5$ & $5,\ 3$ & $31,\ 3$ & -- & $(4)$ & $(1,1,1,2)$ & $(2,3)$\\
$29$ & $S_4$ & $23,\ 3$ & -- & $-6$ & $(1,1,2)$ & $(1,1,3)$ & $(1,1,3)$\\
$31$ & $S_4$ & $3,\ 7$ & -- & $8$ & $(1,1,2)$ & $(1,2,2)$ & $(1,4)$\\
$37$ & $S_5$ & $7,\ 13$ & $7,\ 13$ & -- & $(1,3)$ & $(2,3)$ & $(1,4)$\\
$41$ & $S_4$ & $3,\ 7$ & -- & $6$ & $(1,1,1,1)$ & $(1,1,1,2)$ & $(1,4)$\\
$43$ & $S_5$ & $17,\ 29$ & $31,\ 47$ & -- & $(4)$ & $(2,3)$ & $(1,2,2)$\\
\bottomrule
\end{tabular}
\caption{For $p=11$: $R_{11}=(Y-44)(Y+44)^3(Y+60)$, and the column ``root$/p$'' lists the roots divisible by
$11$. For $p=13,17,23,37,43$: the Galois group of $R_p$ and the witnesses of \cref{lem:WC5}. For
$p=19,29,31,41$: $R_p=(Y-pc)\,g_p$ with $g_p$ a quartic of Galois group $S_4$, the witnesses being primes modulo
which $g_p$ is irreducible, resp.\ has factor degrees $(1,3)$, and the column ``root$/p$'' gives $c$. The last
three columns give the degrees of the irreducible factors of the slope-one quartic
$H_p(X)=p^{-4}R_p(pX)\bmod p$ over $\FF_p$ and of $R_p$ over $\QQ_2$ and $\QQ_3$.}\label{tab:gal}
\end{table}

\begin{computation}\label{comp:galois}
\textup{(1)} For $p\in\{13,17,23,37,43\}$ the hypotheses of \cref{lem:WC5} hold with the primes of
\cref{tab:gal}; hence $R_p$ has Galois group $S_5$ and $P_p$ has Galois group $\mathcal W$.
\textup{(2)} For $p\in\{19,29,31,41\}$, $R_p=(Y-pc)g_p$ with $c=4,-6,8,6$, and $g_p$ has Galois group $S_4$: it
is irreducible modulo one prime and has factor degrees $(1,3)$ modulo another, and a subgroup of $S_4$
containing a $4$-cycle and a $3$-cycle is $S_4$.
\textup{(3)} The squarefree parts of the discriminants of the nine polynomials $R_p$ ($p=13,17,23,37,43$) and
$g_p$ ($p=19,29,31,41$) are multiplicatively independent modulo squares. Consequently the nine splitting
fields are linearly disjoint over $\QQ$: every nontrivial quotient of $S_5$ or $S_4$ has a quotient of order
two, so a nontrivial intersection of one splitting field with the compositum of the others would contain its
quadratic subfield $\QQ(\sqrt{\disc})$, and the quadratic subfields of the compositum of linearly disjoint
fields with groups $S_5$ or $S_4$ are generated by products of the square roots of their discriminants.
\textup{(4)} $P_{13}$ is irreducible modulo $3$, and
$P_{11}=(X^2+60X+11^3)(X^2-44X+11^3)(X^2+44X+11^3)^3$.
\end{computation}

\subsection{Frobenius tori}\label{ss:tori}
The Galois groups give the multiplicative independence of the Frobenius eigenvalues.

\begin{proposition}[Tori of rank six]\label{prop:torus}
Let $p\in\{13,17,23,37,43\}$ and let $\alpha_i$, $p^3/\alpha_i$ $(1\le i\le5)$ be the roots of $P_p$.
\begin{enumerate}
\item The numbers $\beta_i=\alpha_i^2/p^3$ $(1\le i\le5)$ and $p$ are multiplicatively independent.
\item For every $n\ge1$ the $n$-th powers of the ten roots of $P_p$ are distinct.
\item For every prime $\ell\ne p$ the identity component of the Zariski closure of
 $\{\rho_\ell(F_p)^n:n\in\ZZ\}$ is a maximal torus of $\GSp(W_\ell)$.
\end{enumerate}
Consequently, for every prime $\ell$, the group $G_\ell^\circ$ contains a maximal torus $T_\ell$ of
$\GSp(W_\ell)$; the ten weights of $T_\ell$ on $W_\ell\otimes\Qlbar$ are distinct.
\end{proposition}
\begin{proof}
(1) Let $\Lambda=\{m\in\ZZ^5:\prod_i\beta_i^{m_i}\text{ is a root of unity}\}$. An element of the Galois group
$\mathcal W$ of $P_p$ maps $\beta_i$ to $\beta_j^{\pm1}$, and all signed permutations occur
(\cref{comp:galois}); so $\Lambda$ is stable under signed permutations. If $m\in\Lambda$ and $m_1\ne0$,
changing the sign of the first coordinate and subtracting gives $2m_1e_1\in\Lambda$: $\beta_1$ is a root of
unity, so $|\alpha_1|_v^2=|p^3|_v$ for every absolute value $v$ of $\Qbar$. Applying this to a place above $p$
and to all conjugates of $\alpha_1$, which are all the roots of the irreducible polynomial $P_p$, every root of
$P_p$ has $p$-adic valuation $\frac32$, and $p$ divides $w_1(p)$. This contradicts \cref{comp:frob}(e). Hence
$\Lambda=0$. If $p^a\prod\beta_i^{m_i}$ is a root of unity, taking complex absolute values, where
$|\beta_i|=1$, gives $a=0$, and then $m=0$.

(2) An equality $\alpha_i^n=\alpha_j^n$ with $i\ne j$, $\alpha_i^n=(p^3/\alpha_j)^n$, or
$\alpha_i^n=(p^3/\alpha_i)^n$ gives $(\beta_i\beta_j^{-1})^n=1$, $(\beta_i\beta_j)^n=1$ or $\beta_i^n=1$,
against~(1).

(3) By~(2), $\rho_\ell(F_p)$ has ten distinct eigenvalues and is diagonalisable over $\Qlbar$. The Zariski
closure of the group it generates is a diagonalisable group whose character group is the subgroup of
$\Qbar^\times$ generated by the eigenvalues; this subgroup has rank six by~(1), since $\alpha_i^2=\beta_ip^3$.
Its identity component is a torus of dimension six, the rank of $\GSp_{10}$.

The consequence follows by taking $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$: a connected subgroup of the
Zariski closure of a subgroup of $\rho_\ell(\GQ)$ lies in $G_\ell^\circ$. The weights of a maximal torus of
$\GSp_{10}$ in the standard representation are distinct.
\end{proof}

\section{Semisimplicity and the shape of the monodromy groups}\label{sec:structure}

This section proves parts~(1) and~(2) of \cref{thm:A}. The order is: stable subspaces are nondegenerate
(\cref{ss:semisimple}); a connected group of maximal rank acting irreducibly is everything
(\cref{ss:lie}); the prime $3$ (\cref{ss:three}); the summands are stable under the whole Galois group
(\cref{ss:stable}).

\subsection{Stable subspaces are nondegenerate}\label{ss:semisimple}
The determinant of a stable subspace is a character of known shape, and the independence of the Frobenius
eigenvalues then forces the subspace to be a sum of hyperbolic planes.

\begin{lemma}\label{lem:det}
Let $\ell$ be a prime and $D\subset W_\ell\otimes\Qlbar$ a $\GQ$-stable subspace of dimension $d$. Then $d$ is
even, and for every prime $p\notin S_0\cup\{\ell\}$ there is a root of unity $\zeta_p$ with
\begin{equation}\label{eq:det}
 \det(F_p\mid D)=\zeta_p\,p^{3d/2}.
\end{equation}
\end{lemma}
\begin{proof}
The subspace $D$ is defined over a finite extension $E$ of $\Ql$, and $\psi=\det D\colon\GQ\to E^\times$ is a
continuous character, unramified outside $S_0\cup\{\ell\}$ and de~Rham at $\ell$, being a subquotient of a
tensor power of $W_\ell\otimes E$. A de~Rham character of $\Gal(\Qlbar/\Ql)$ coincides with an integral power
$\chi_\ell^{-k}$ of the cyclotomic character on an open subgroup of the inertia group~\cite[Chapter~III]{Serre68}.
So $\psi\chi_\ell^{k}$ has finite image on the inertia group at $\ell$. At a prime $s\ne\ell$ the image of the
inertia group under any continuous character with values in $E^\times$ is finite: the wild inertia group is a
pro-$s$ group, whose image in the group of units of $E$, which has an open pro-$\ell$ subgroup,
is finite. Raise the local character to the order of that finite
image to obtain a character $\theta$ trivial on wild inertia.
Arithmetic Frobenius acts on tame inertia by raising to the power
$s$, so $\theta(\tau)=\theta(\tau^s)$ for each inertia element
$\tau$. Thus $\theta(\tau)^{s-1}=1$ and the original character
also has bounded exponent, hence finite image on inertia. By the Kronecker--Weber theorem the abelianisation of $\GQ$ is the product of the
inertia groups $\ZZ_s^\times$; a continuous character which is trivial on almost all of them and of finite
image on the others has finite image. Hence
\[
 \psi=\chi_\ell^{-k}\cdot\epsilon,\qquad\epsilon\ \text{of finite order},\qquad
 \det(F_p\mid D)=p^{k}\,\epsilon(F_p).
\]
The left side is a product of $d$ roots of $P_p$, of absolute value $p^{3d/2}$ in every complex embedding
by \ref{P1}. Therefore $k=3d/2$ and $d$ is even.
\end{proof}

\begin{proposition}[Semisimplicity]\label{prop:semisimple}
Let $\ell$ be a prime. Every $\GQ$-stable subspace $D$ of $W_\ell\otimes\Qlbar$ is nondegenerate for the
pairing, and $W_\ell\otimes\Qlbar=D\oplus D^\perp$. In particular $W_\ell$ is a semisimple representation of
$\GQ$ and $G_\ell$ is a reductive group.
\end{proposition}
\begin{proof}
Let $p=13$ if $\ell\ne13$ and $p=17$ if $\ell=13$, and $F=\rho_\ell(F_p)$. By \cref{prop:torus}(2), $F$ has ten
distinct eigenvalues $\alpha_i$, $\alpha_i'=p^3/\alpha_i$, with eigenlines $L_i$, $L_i'$. Since
$\langle Fx,Fy\rangle=p^3\langle x,y\rangle$, two eigenlines are orthogonal unless the product of their
eigenvalues is $p^3$; as the pairing is perfect, $\langle L_i,L_i'\rangle\ne0$ and $L_i\oplus L_i'$ is a
hyperbolic plane orthogonal to the other eigenlines. The subspace $D$ is stable under $F$, hence a sum of
eigenlines; let $u_i,v_i\in\{0,1\}$ record whether $L_i\subset D$, $L_i'\subset D$. Then $d=\sum_i(u_i+v_i)$ and,
by~\eqref{eq:det},
\[
 \prod_{i=1}^5\alpha_i^{u_i}\Bigl(\frac{p^3}{\alpha_i}\Bigr)^{v_i}=\zeta_p\,p^{3d/2}
 \quad\Longrightarrow\quad
 \prod_{i=1}^5\Bigl(\frac{\alpha_i^2}{p^3}\Bigr)^{u_i-v_i}
 =\zeta_p^2\ p^{3d-3\sum_i(u_i-v_i)-6\sum_iv_i}=\zeta_p^2 ,
\]
where the middle expression is obtained by squaring and the exponent of $p$ vanishes because
$d=\sum_i(u_i+v_i)$. By \cref{prop:torus}(1), $u_i=v_i$ for all $i$. So $D$ is the sum of the hyperbolic planes
$L_i\oplus L_i'$ with $u_i=1$: it is nondegenerate, and $D^\perp$, which is $\GQ$-stable because the pairing is
equivariant up to the character $\chi_\ell^{-3}$, is a complement. A representation whose extension of scalars
to $\Qlbar$ is semisimple is semisimple, and the Zariski closure of a group acting semisimply and faithfully is
reductive.
\end{proof}

\subsection{Connected subgroups of maximal rank}\label{ss:lie}
The following elementary lemma replaces the classification of subgroups of maximal rank.

\begin{lemma}\label{lem:maxrank}
Let $V$ be a symplectic space of dimension $2g$ over an algebraically closed field of characteristic zero and
$H\subset\GSp(V)$ a connected closed subgroup which contains a maximal torus $T$ of $\GSp(V)$ and acts
irreducibly on $V$. Then $H\supset\Sp(V)$.
\end{lemma}
\begin{proof}
Let $\Omega=\{\pm e_1,\dots,\pm e_g\}$ be the set of weights of $T\cap\Sp(V)$ on $V$ and $\Phi$ the root system
of $\Sp(V)$, of type $C_g$: its elements are the differences $\omega'-\omega$ of two distinct weights
$\omega,\omega'\in\Omega$, and each root space $\mathfrak g_\alpha$ is a line. For a root $\alpha$ and a weight
$\omega$ such that $\omega+\alpha$ is a weight, $\mathfrak g_\alpha$ maps the weight line $V_\omega$ onto
$V_{\omega+\alpha}$. The Lie algebra $\mathfrak h$ of $H$ is stable under $T$, so
$\mathfrak h\cap\mathfrak{sp}(V)=\mathfrak t\oplus\bigoplus_{\alpha\in\Phi'}\mathfrak g_\alpha$ for a subset
$\Phi'\subset\Phi$. Consider the directed graph on $\Omega$ with an edge $\omega\to\omega'$ whenever
$\omega'-\omega\in\Phi'$. The sum of the weight lines that can be reached from a given $\omega$ is stable under
$\mathfrak h$, hence under $H$; by irreducibility every weight can be reached from every other. Let
$\omega=\omega_0\to\omega_1\to\dots\to\omega_k=\omega'$ be a path without repeated vertices. By induction on
$k$, $\omega_{k-1}-\omega_0\in\Phi'$; also $\omega_k-\omega_{k-1}\in\Phi'$, and the sum $\omega_k-\omega_0$ of
these two roots is a root. In a semisimple Lie algebra
$[\mathfrak g_\alpha,\mathfrak g_\beta]=\mathfrak g_{\alpha+\beta}$ whenever $\alpha,\beta,\alpha+\beta$ are
roots; as $\mathfrak h$ is a Lie algebra, $\omega_k-\omega_0\in\Phi'$. Hence $\Phi'=\Phi$,
$\mathfrak h\supset\mathfrak{sp}(V)$ and $H\supset\Sp(V)$.
\end{proof}

\subsection{The prime 3}\label{ss:three}
At $\ell=3$ two Frobenius polynomials give irreducibility on every open subgroup.

\begin{proposition}\label{prop:three}
$G_3=\GSp_{10}$, and the image of $\GQ$ in $\GSp(W_3)$ is open. More generally, for every prime $\ell$ with
$G_\ell=\GSp_{10}$ the image $\Gamma_\ell=\rho_\ell(\GQ)$ is open in $\GSp(W_\ell)(\Ql)$.
\end{proposition}
\begin{proof}
Let $H\subset\GQ$ be an open subgroup and $n\ge1$ with $F_{13}^n,F_{11}^n\in H$ for suitable Frobenius
elements.

\emph{Irreducibility over $\QQ_3$.} Since $P_{13}$ is irreducible modulo $3$ (\cref{comp:galois}(4)), its roots
generate the unramified extension of degree ten of $\QQ_3$ and are permuted transitively by its Galois group.
The $n$-th powers of the roots are distinct (\cref{prop:torus}(2)) and permuted transitively by the same group,
so the characteristic polynomial of $\rho_3(F_{13})^n$ is irreducible over $\QQ_3$. Hence $W_3$ is an
irreducible representation of $H$ over $\QQ_3$, and $\Delta=\End_H(W_3)$ is a division algebra.

\emph{Absolute irreducibility.} The factor $X^2+60X+11^3$ of $P_{11}$ has discriminant $-4\cdot431$, and
$-431\equiv1$ modulo $3$ is a square in $\QQ_3$: the factor has two roots in $\QQ_3$. One of them, $\alpha$, is an
$11$-adic unit, because $11\nmid60$, and the other nine roots of $P_{11}$ have $11$-adic valuations $1$, $2$ or
$3$. So $\alpha^n$ is a simple eigenvalue of $\rho_3(F_{11})^n$, with an eigenline defined over $\QQ_3$. Every
element of $\Delta$ commutes with $\rho_3(F_{11})^n$ and preserves this line; this gives a homomorphism of
$\QQ_3$-algebras $\Delta\to\QQ_3$, injective because $\Delta$ is a division algebra. Hence $\Delta=\QQ_3$ and
$W_3$ is absolutely irreducible as a representation of $H$.

\emph{Conclusion.} Applying this to $H=\rho_3^{-1}(G_3^\circ)$ shows that $G_3^\circ$ acts irreducibly on
$W_3\otimes\overline{\QQ}_3$. It contains a maximal torus by \cref{prop:torus}. By \cref{lem:maxrank},
$G_3^\circ\supset\Sp_{10}$; the multiplier $\chi_3^{-3}$ has infinite image, so $G_3=\GSp_{10}$.

\emph{Openness.} Let $G_\ell=\GSp_{10}$. The Lie algebra $\mathfrak l$ of the compact $\ell$-adic Lie group
$\Gamma_\ell$ is stable under the adjoint action of $\Gamma_\ell$, hence of its Zariski closure: it is an ideal
of $\mathfrak{gsp}_{10}=\mathfrak{sp}_{10}\oplus\Ql$. If it did not contain $\mathfrak{sp}_{10}$, it would lie in
the centre, the image of $\Gamma_\ell$ in the adjoint group would be finite, and $\Gamma_\ell$ would not be
Zariski dense in $\GSp_{10}$. The multiplier $\chi_\ell^{-3}$ has open image in $\ZZ_\ell^\times$. Hence
$\mathfrak l=\mathfrak{gsp}_{10}$ and $\Gamma_\ell$ is open.
\end{proof}

\subsection{The summands are stable}\label{ss:stable}
It remains to show that $G_\ell$ does not permute the irreducible summands of $G_\ell^\circ$. This is the only
step of the proof of \cref{thm:A}(2) that transfers information from the prime $3$ to another prime.

\begin{lemma}\label{lem:measure}
Let $\ell'$ be a prime with $G_{\ell'}=\GSp_{10}$ and $Z\subsetneq\GSp_{10}$ a Zariski closed subset stable
under conjugation. Then the set of primes $p\notin S_0\cup\{\ell'\}$ with $\rho_{\ell'}(F_p)\in Z$ has natural
density zero.
\end{lemma}
\begin{proof}
The image $\Gamma_{\ell'}$ is open in $\GSp_{10}(\QQ_{\ell'})$ by \cref{prop:three}, and $Z\cap\Gamma_{\ell'}$
is a closed subset of Haar measure zero, since $Z$ has smaller dimension than the connected group $\GSp_{10}$.
The assertion is then the Chebotarev density theorem for infinite extensions unramified outside a finite set,
applied to the closed conjugation-stable set $Z\cap\Gamma_{\ell'}$, whose boundary has measure
zero~\cite[Chapter~I, Section~2.2, Corollary~2]{Serre68}; see also~\cite[Section~4.1]{Serre}.
\end{proof}

\begin{proposition}\label{prop:stable}
Let $\ell$ be a prime and let $W_\ell\otimes\Qlbar=\bigoplus_{i=1}^hD_i$ be the decomposition into irreducible
representations of $G_\ell^\circ$. Then the $D_i$ are pairwise non-isomorphic, each $D_i$ is stable under
$\GQ$, the decomposition is orthogonal, and
$G_\ell=\{(B_i)\in\prod_i\GSp(D_i):\mu(B_1)=\dots=\mu(B_h)\}$.
\end{proposition}
\begin{proof}
The torus $T_\ell\subset G_\ell^\circ$ of \cref{prop:torus} has ten distinct weights on $W_\ell\otimes\Qlbar$, so
the decomposition is unique and its summands are pairwise non-isomorphic; the group $G_\ell$ permutes them.

\emph{No permutation.} Suppose that some element of $\rho_\ell(\GQ)$ induces a nontrivial permutation. The set
$\mathcal C\subset\GQ$ of elements inducing a nontrivial permutation is open, closed, stable under conjugation
and nonempty, so the set of primes $p$ with $F_p\in\mathcal C$ has positive density by Chebotarev's theorem. Let
$\tau\in\mathcal C$, $g=\rho_\ell(\tau)$, and let $D_1,gD_1,\dots,g^{m-1}D_1$ be a cycle of length $m\ge2$ of the
permutation. Then $g^m$ stabilises $D_1$ and $gD_1$, and its restriction to $gD_1$ is conjugate by $g$ to its
restriction to $D_1$; so $g^m$, and hence $g^N$ for $N=10!$, has a repeated eigenvalue. The discriminant of
the characteristic polynomial of $g^N$ is a polynomial in the coefficients of the characteristic polynomial of
$g$; it defines a conjugation-stable Zariski closed subset $Z$ of $\GSp_{10}$, proper because a generic element
of a maximal torus has distinct $N$-th powers of eigenvalues. For $p$ with $F_p\in\mathcal C$ the polynomial
$P_p$ satisfies this condition, hence $\rho_3(F_p)\in Z$. This contradicts \cref{lem:measure} with $\ell'=3$.

\emph{Orthogonality.} Each $D_i$ is therefore $\GQ$-stable, hence nondegenerate by \cref{prop:semisimple}; the
pairing induces a $G_\ell^\circ$-equivariant map from $D_i$ to the dual of $D_j$ twisted by the multiplier,
which is isomorphic to $D_j$; for $i\ne j$ this map is zero. So the decomposition is orthogonal and $G_\ell$ is
contained in the group $G(D)$ of the statement.

\emph{Equality.} The group $G(D)$ is connected, being an extension of $\Gm$ by $\prod_i\Sp(D_i)$, and $T_\ell$
is a maximal torus of it. The Lie algebra of $G_\ell^\circ$ is stable under $T_\ell$; the roots of
$\prod_i\Sp(D_i)$ with respect to $T_\ell$ are distinct characters; and $G_\ell^\circ$ acts irreducibly on each
$D_i$. The argument of \cref{lem:maxrank}, applied in each $D_i$ to the root spaces of $\Sp(D_i)$ contained in
the Lie algebra of $G_\ell^\circ$, shows that this Lie algebra contains $\bigoplus_i\mathfrak{sp}(D_i)$. Hence
$G_\ell^\circ\supset\prod_i\Sp(D_i)$, and since the multiplier is surjective, $G_\ell^\circ=G(D)=G_\ell$.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $\ell$ be a prime.
\begin{enumerate}
\item If $W_\ell$ is irreducible over $\Ql$, then it is absolutely irreducible.
\item If $h_\ell\ge2$, there is a nonzero proper $\GQ$-stable subspace $D_0\subset W_\ell$, defined over
 $\Ql$, nondegenerate, of dimension $2$ or $4$; for every $p\notin S_0$ the polynomial $R_p$ has a monic factor
 of degree $\frac12\dim D_0$ with coefficients in $\Zl$.
\item If the dimensions of the summands $D_i$ of \cref{prop:stable} are pairwise distinct, every $D_i$ is
 defined over $\Ql$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The division algebra $\Delta=\End_{\GQ}(W_\ell)$ acts $\Ql$-linearly on $D_{\dR}(W_\ell)$, by functoriality,
and preserves its filtration; it acts on $\operatorname{gr}^0D_{\dR}(W_\ell)$, which has dimension one by
\ref{P3}. This gives an injective homomorphism of $\Ql$-algebras $\Delta\to\Ql$. So $\Delta=\Ql$, and a
semisimple representation with scalar commutant is absolutely irreducible.

(3) The group $\Gal(\Qlbar/\Ql)$ acts on $W_\ell\otimes\Qlbar$ through the second factor, commuting with $\GQ$;
it permutes the summands $D_i$, which are the isotypic components, preserving dimensions. If the dimensions are
distinct each $D_i$ is stable, hence defined over $\Ql$.

(2) By~(1), $W_\ell$ is reducible over $\Ql$; let $D_0$ be a proper nonzero stable subspace over $\Ql$. By
\cref{prop:semisimple} it is nondegenerate and $D_0^\perp$ is a stable complement; replacing $D_0$ by
$D_0^\perp$ if necessary, $\dim D_0\le5$, and the dimension is even by \cref{lem:det}. For $p\notin S_0$,
$p\ne\ell$, the restriction of $F_p$ to $D_0$ is a symplectic similitude of multiplier $p^3$, so its
characteristic polynomial is $X^{d/2}r(X+p^3/X)$ with $d=\dim D_0$ and $r\in\Ql[Y]$ monic of degree $d/2$, as in
the proof of \ref{P2}, and $r$ divides $R_p$; its roots are algebraic integers, so $r\in\Zl[Y]$. For $p=\ell$
the same argument applies to the crystalline Frobenius on $D_{\cris}(D_0)\subset D_{\cris}(W_\ell)$, which is a
symplectic similitude of multiplier $\ell^3$ with characteristic polynomial dividing $P_\ell$ by \ref{P1}.
\end{proof}

\begin{proof}[Proof of \cref{thm:A}\textup{(1), (2)}]
Part~(1) is \cref{prop:semisimple}. Part~(2) is \cref{prop:stable}, with $h_\ell=h$ and $2g_i=\dim D_i$; the
summands are absolutely irreducible representations of $\GQ$ because $G_\ell=G(D)$ acts irreducibly on each
$D_i$. The group $G(D)$ equals $\GSp_{10}$ exactly when $h_\ell=1$, and by \cref{lem:descent}(1) this holds
exactly when $W_\ell$ is irreducible over $\Ql$.
\end{proof}

\section{Application to an open set of local conditions}
We call a reciprocal tuple nondegenerate if the row entries are nonzero
and distinct within each row and no product of one entry per row is one.
\begin{corollary}[All coefficient primes]\label{ram:W}
Use the external input of \cref{ram:b}. For the rows
\eqref{eq:lift}, and also for every nondegenerate rational
reciprocal tuple with the same ordered unit reductions at
$11,13,17$, the representations $W_\ell$ are strongly absolutely
irreducible and $G_\ell=\GSp_{10}$ at every prime $\ell$.
These tuples are Zariski dense in the reciprocal parameter space.
The assertion concerns algebraic monodromy. It makes no assertion
about the image on a chosen integral lattice.
\end{corollary}
\begin{proof}
The construction of \cref{ss:setting} works over the smooth locus of
the family. On varying the tuple, the elliptic curve in \ref{F1}
and the polynomials outside the prescribed reductions may change.
Over the connected nondegenerate open set of the reciprocal torus,
the ranks of the projectors are locally constant by smooth proper
base change. The Hodge ranks are locally constant as well, since
the Hodge bundles and the images of the idempotents on their graded
pieces are vector bundles. One can first adjoin the square roots
to define the operators and then descend the projectors as in
\ref{F1}. Thus the ranks and weights used here persist throughout
this locus. Enlarge $S_0$ by the primes of bad parameters. On the
prescribed reductions the twisted and untwisted sums agree with the
displayed fibre by \cref{lem:twisted}. The proof of \cref{thm:A}
uses only these reductions. Semisimplicity uses $13,17$ and the
full group at three uses $11,13$. Hence irreducibility over $\Ql$
implies $G_\ell=\GSp_{10}$ for each such tuple.
In the notation of \cref{ss:data} we have
\begin{align*}
 P_{13}(X)&=X^5 R_{13}(X+13^3/X),\\
 R_{13}(T)&=T^5+14T^4-12792T^3-100048T^2+37436880T-114244000.
\end{align*}
Here is an independent short check of the irreducibility used
in \cref{comp:frob}. In ascending coefficient
order the reduction $f$ of $P_{13}$ modulo three is
$(1,2,2,1,1,0,1,1,2,2,1)$. Cubing and reducing modulo $f$ gives
\[
 \begin{array}{c|l|c}
 j& X^{3^j}\bmod f\ \text{in ascending order}
     &\gcd(f,X^{3^j}-X)\\ \hline
 2 &(0,0,0,0,0,0,0,0,0,1)&1\\
 5 &(1,1,2,2,0,2,2,1,1,2)&1\\
 10&(0,1)&f
 \end{array}
\]
The last row gives squarefreeness and forces all factor degrees
to divide ten. The other rows rule out degrees $1,2,5$.
This calculation is reproduced by \file{ten.py} using integer
arithmetic.

The splitting field of $P_{13}$ therefore has a Frobenius acting
as a ten-cycle on its roots. By Chebotarev there are infinitely
many rational primes $a$ with this cycle type, avoiding $2,5,13$
and the discriminant. At each of them $P_{13}$ is irreducible
modulo $a$, hence over $\QQ_a$. A nonzero proper invariant
subspace of $W_a$ would give a proper factor for this single
Frobenius. Thus $G_a=\GSp_{10}$.

By the openness argument in \cref{prop:three},
each of these places is large. Indeed the Lie algebra of the
compact image is an ideal of $\mathfrak{gsp}_{10}$ by Zariski
density. If it missed the simple summand $\mathfrak{sp}_{10}$,
it would be central and the compact adjoint image would be
zero-dimensional, hence finite, contradicting density. The
multiplier has open image, so the Lie algebra is full, giving
openness. Apply \cref{ram:b} and then the structural implication
at each $\ell$. This uses neither an all-prime conclusion nor a
density-one assertion about the earlier system.

Finally one can choose seven row entries independently in the three
prescribed residue classes and recover the eighth by reciprocity.
Each allowed coordinate contains an infinite arithmetic progression,
so the product is Zariski dense by induction on the number of
coordinates. Removing the proper degeneracy loci preserves density.
\end{proof}

\section*{Open question}
In \cref{ram:a}, divisibility holds at every prescribed place for
the same Frobenius polynomial. The proof of sharpness chooses a
factor separately at each place. For which systems and degrees $k$
can one choose a single field $L$ and a single factor $Q$ attaining
the lower index at some $w\mid\lambda$ for each $\lambda\in\Lam$?
The local cyclic constructions alone do not identify the required
subsets of roots in one global Galois orbit.

\section*{Code and reproducibility}\label{sec:code}
The reproducibility supplement \cite{CodeZenodo} has the reserved
Zenodo DOI \href{https://doi.org/10.5281/zenodo.25883713}{10.5281/zenodo.25883713}. The DOI becomes
active upon publication of the deposit.
\par\smallskip
The program \file{ten.py} checks the ten-cycle with integer
arithmetic. The character sums and signed permutations are
specified in \cref{ss:data,ss:galois}. The archive includes their
implementations and the local polynomial tables.
\section*{Provenance and verification}
OpenAI ChatGPT and Codex assisted with mathematical development,
drafting and verification of the finite calculation. The local
and global arguments are written proofs. The formal result cited
in \cite{ATC} is an external input to the geometric applications.

\end{document}